\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.21in,textheight=9in,top=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz}
\usepackage[unicode,colorlinks]{hyperref}
\definecolor{ink}{RGB}{25,54,92}
\definecolor{rust}{RGB}{163,64,23}
\definecolor{pine}{RGB}{27,102,79}
\hypersetup{linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Yan-cheng Lin},pdftitle={Static equilibrium of three pairwise separated convex bodies in general relativity}}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Div}{\operatorname{div}}

\newcommand{\met}{\gamma}
\newcommand{\Ein}{\mathcal G}
\newcommand{\euc}{\delta}
\newcommand{\Op}{\mathcal R}

\newcommand{\B}{\mathcal B}
\newcommand{\Lx}{\mathcal L}

\newcommand{\vol}{\mathrm{vol}}

\newcommand{\mink}{\eta}
\newcommand{\om}{\omega}
\newcommand{\prooflink}[1]{\texttt{\small #1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Static equilibrium of three pairwise separated\\[4pt]
convex bodies in general relativity\par}
\vspace{9pt}
{\large Yan-cheng Lin}\\[3pt]
{\small Anhui University of Chinese Medicine, China (present affiliation)}\\
{\small\href{mailto:yancheng-lin@outlook.com}{\texttt{yancheng-lin@outlook.com}}}
\end{center}
\begin{abstract}
A plane separating two groups of positive Newtonian masses makes static balance impossible. With three convex bodies, each pair can have a separating plane even though no plane separates the system into groups. We exploit this distinction to construct smooth, asymptotically flat static solutions of the Einstein equations. The three bodies are strictly geodesically convex, have positive Komar masses and lie at positive distances from one another. Both the dominant and the strong energy conditions hold strictly in their interiors. The ratio of each principal stress in absolute value to the energy density tends uniformly to zero in the weak field. We move four concentrations of mass inside each fixed body, first to balance the filled Newtonian bodies and then to restore balance in the relativistic field. An integral operator produces a symmetric stress controlled by the density all the way to the surface. We also obtain companions with a density jump and the same exterior, and prove a separate twelve-dimensional nondegeneracy result for the Newtonian configuration.
\end{abstract}

\section{Which plane separates the bodies?}
Cut a Newtonian system into two nonempty groups by a plane in vacuum. Every gravitational force across the cut has a component pointing from the first side towards the second when measured on the first group. Forces within that group cancel in pairs. No arrangement of internal stresses can supply the missing force.

Now try the same argument with three bodies $A,B,C$. Suppose a plane puts all of $A$ on the left and all of $B$ on the right. What if it cuts $C$? The force of $B$ on $A$ still points to the right in its normal component. The force of $C$ on $A$ need not. The distinction matters even when \emph{every} pair admits a separating plane.

We construct a configuration in which these forces cancel on each body and so do their torques. All the mass densities are positive in the interiors. The mechanism survives passage to general relativity with stresses as small a fraction of the density as desired.

\subsection*{The physical statement}
Write the static metric and the Einstein equation as
\[
 \met=-V^2\,\dd t^2+g,\qquad \Ein(\met)=8\pi G T
 \quad\text{on }\R\times\R^3.
\]
The lapse $V$ tends to one at infinity. Stationary observers have velocity $V^{-1}\partial_t$. They measure energy density $\rho$, zero energy flux and spatial stress $S$. Denote the eigenvalues of $g^{-1}S$ by $p_j$ and put $\Theta=\rho+\tr_g S$. With $\Delta_g=\Div_g\nabla_g$, the lapse equation reads
\begin{equation}\label{lapse}
 \Delta_g V=4\pi G V\Theta.
\end{equation}
Thus $\Theta$ is the active density. We allow anisotropic stress and impose conservation without prescribing a material equation of state.

\begin{theorem}\label{main}
There are three fixed bounded open sets $D_0,D_1,D_2$ in $\R^3$ and one family of smooth static solutions issuing from Minkowski space at $G=0$ with the following properties for all sufficiently small $G>0$.
\begin{enumerate}
\item Each $K_i=\overline{D_i}$ is a smooth closed ball up to diffeomorphism. For each pair, an open slab of positive width between parallel affine planes puts the two closed bodies on opposite sides. The third body may cross that slab. No affine plane puts a nonempty proper subcollection and its complement in opposite closed half-spaces. These statements refer to the fixed spatial chart.
\item The tensor $T$ is conserved. On each slice its nonzero set is precisely $\bigcup_i D_i$ and its closed support has the three components $K_i$. In each interior $\rho>0$, $\Theta>0$ and the dominant and strong energy conditions hold strictly. Moreover
\[
 \sup_{x\in\bigcup_iD_i}\max_j |p_j(x)|/\rho(x)\longrightarrow0
 \quad(G\downarrow0).
\]
Each Komar mass is positive. Their sum is the total Komar and ADM mass.
\item Every pair of distinct points of $K_i$ is joined by a minimizing spatial geodesic, and every such segment lies in $D_i$ except at its endpoints. Different bodies have positive physical distance.
\item There is one asymptotically flat end. The lapse is everywhere positive, all spacetime geodesics are affinely complete, and from each event a future null geodesic escapes to arbitrarily large radius. The metric converges globally in Cartesian $C^2$ to Minkowski space, with exterior falloff constants tending to zero.
\end{enumerate}
\end{theorem}

More precisely, for any $a>0$ one can fix $0<a'<\min(a,1)$ and then, for any $\eps>0$, take a whole interval $0<G<G_0$ on which $|p_j|<a'\rho$ in matter. On the same interval each component of $u=\met-\mink$, where $\mink$ is the Minkowski metric, satisfies
\begin{equation}\label{small}
 |\partial^k u|\le\eps\quad\text{everywhere},\qquad
 r^{1+k}|\partial^k u|\le\eps\quad(r=|x|\ge4),\qquad 0\le k\le2 .
\end{equation}
Equivalently one can set the coupling to one and use the stress-energy tensor $GT$. The relative stress bound survives this change of units.

\paragraph{What the result resolves.}
Pairwise separation and individual strict convexity, even with both energy conditions, cannot exclude all static systems of two or more bodies. Our construction uses the third body to cancel the normal force. With two, pairwise and group separation coincide. In a different two-body construction~\cite{Lin}, local negative active density is essential. Here $\Theta$ stays positive throughout the matter.

The Newtonian plane argument is discussed by Beig~\cite[Sec.~2]{Beig}. The relativistic rigidity theorem of Beig and Schoen~\cite[Theorem 2.2]{BS} uses a closed noncompact totally geodesic surface in a vacuum neighbourhood. Our pairwise planes have neither that geometric requirement nor the requirement of missing the third body. Andersson and Schmidt~\cite{AS} construct relativistic elastic systems from Newtonian equilibria. Our emphasis is on the geometry of three individually convex bodies and the pointwise stress estimate. The freedom to choose a conserved tensor is important to the proof.

\paragraph{Route to the solution.}
First we replace the search for a mass distribution by a problem with twelve points and two unknowns. We then spread out the masses inside fixed convex regions. The relativistic problem has a local part, finding a stress that enforces conservation, and a finite-dimensional part, removing the net forces and torques. The same two unknowns solve the latter problem again. After proving Theorem~\ref{main} we give a second solution with a sharp surface and exactly the same vacuum field. The last section of the proof studies what happens when the Newtonian symmetry restriction is lifted.

\section{A balanced configuration with twelve mass points}\label{seed}
\subsection{Why two numbers can determine eighteen conditions}
Take $R$ to be rotation through $2\pi/3$ about the $z$-axis and $S_0$ the half-turn about the $x$-axis. They satisfy $S_0RS_0=R^{-1}$ and generate a group of six proper rotations. Arrange the first body to be invariant under $S_0$ and obtain the other two by $R$ and $R^2$. The half-turn exchanges these two.

The force on body zero and its torque about the origin must both be fixed by $S_0$. Each therefore has only an $x$ component. The other two bodies inherit both vectors by rotation. If we can make these two scalars zero, all eighteen balance conditions hold. Proper rotations are useful here because forces and torques transform in the same way.

Start with the following points in body zero. They represent places where we will concentrate the density.
\[
\begin{array}{c|rrr|c}
 &x&y&z&\text{mass}\\\hline
 P&1&10&15/2&21/44\\
 Q&5&4&-4&1/44\\
 S_0P&1&-10&-15/2&21/44\\
 S_0Q&5&-4&4&1/44
\end{array}
\]
To adjust the surviving force and torque, translate the group by $c$ along $x$ and rotate it about $x$ through $\theta=2\arctan t$. Both operations commute with $S_0$. Write $q=(c,t)$ and denote the resulting four points by $X_0(q)$. Thus
\[
 (x,y,z)\mapsto(x+c,Ay-Bz,By+Az),\qquad
 A=\frac{1-t^2}{1+t^2},\quad B=\frac{2t}{1+t^2}.
\]
Set $X_i=R^i X_0$. The rational rotation formula leaves only square roots and rational operations in the balance test. With the Newtonian coupling scaled out, the two quantities we must cancel are
\begin{equation}\label{force}
 f(q)=\sum_{\substack{x\in X_0\\y\in X_1\cup X_2}}
 \frac{m_xm_y}{|y-x|^3}
 \binom{y_1-x_1}{x_2y_3-x_3y_2}.
\end{equation}
The second row is the first component of $x\times(y-x)$. Only interactions between different bodies enter. Individual points need not be in equilibrium.

\subsection{A small box with an exact root}
A numerical search suggests where to look. The following certificate establishes a zero independently of how the search was made. Let $\B$ be the closed square in the maximum norm with centre and radius
\[
 q_c=\left(-\frac{30443956137}{10^{12}},\frac{170162127}{31250000000}\right),
 \qquad h=10^{-7}.
\]
Use the following approximate inverse of $Df(q_c)$, treating every entry as exact:
\[
 Y=\begin{pmatrix}-34282037/25000&-7474223/100000\\
 -1868611/50000&813363/100000\end{pmatrix}.
\]
We need room to round off the convex hulls of the point sets and spread out their masses. We therefore check separation on the very same square on which we find the root.
\begin{lemma}\label{root}
There is a unique zero $q_*$ of $f$ in $\B$. Its derivative is invertible. Throughout $\B$, the functional
$L(x)=-\sqrt3\,x_1+x_2-\tfrac98 x_3$
is less than $-1/10$ on $X_0$ and greater than $1/10$ on $X_1$.
\end{lemma}
\begin{proof}
Here are outward bounds, with the matrix norm given by the largest absolute row sum:
\begin{align*}
 \|Yf(q_c)\|_\infty&< 2\cdot10^{-13},&
 \sup_{\B}\|I-YDf\|_\infty&< 0.000168,\\
 \max_{X_0}L&<-0.1134,&\min_{X_1}L&>0.1134 .
\end{align*}
In particular $q\mapsto q-Yf(q)$ has Lipschitz constant below $1/100$ on $\B$ and moves its centre by less than $h/100$. It maps the square strictly inside itself. Since $\|I-YDf\|<1$, both square factors $Y,Df$ are invertible. The contraction theorem now gives the asserted unique zero and the interval projections give the separation.

For reproducibility, the following specifies the interval calculation. Represent endpoints by integers in units of $2^{-140}$. Enclose each rational input by rounding down and up. Add endpoints exactly, take the minimum and maximum of the four products before rounding back outwards, and reverse endpoints for reciprocals away from zero. For a positive endpoint $n$ the lower integer square root is $\lfloor\sqrt{2^{140}n}\rfloor$, with the upper one increased by one unless exact. Propagate triples of value and two first derivatives by the sum, product, reciprocal and square-root rules, starting with $(c,1,0)$ and $(t,0,1)$. Use the rotation formula above, then for each of the 32 terms form $d=y-x$, $b=d\cdot d$ and $(b\sqrt b)^{-1}$. Use $x_2d_3-x_3d_2$ for the torque numerator. The minimum lower bound for $b$ exceeds 25. Evaluate the value at the centre and derivatives over the full square. The companion's \prooflink{intervalPair.py} gives the exact loop and rational checks.
\end{proof}

The four points in each group span a tetrahedron. The projections below show why a plane that separates a pair can fail to separate the system.
\begin{center}
\begin{tikzpicture}[x=1.29cm,y=.65cm,font=\small]
\draw[gray!60] (0,-.45)--(0,2.48);
\foreach \y/\a/\b/\colorname/\lbl in {2/-3.533/-.113/ink/0,1/.113/3.533/rust/1,0/-4.040/4.040/pine/2}{
\node[anchor=east,text=\colorname] at (-4.25,\y) {$X_{\lbl}$};
\draw[line width=1.8pt,\colorname] (\a,\y)--(\b,\y);
}
\foreach \x in {-3.533,-1.830,-.316,-.113}{\fill[ink] (\x,2) circle (1.8pt);}
\foreach \x in {3.533,1.830,.316,.113}{\fill[rust] (\x,1) circle (1.8pt);}
\foreach \x in {-4.040,-2.002,2.002,4.040}{\fill[pine] (\x,0) circle (1.8pt);}
\draw[gray!60] (-4.15,-.45)--(4.15,-.45);
\foreach \x/\v in {-3.69/-20,-2.312/-5,-.881/-1,0/0,.881/1,2.312/5,3.69/20}{\draw (\x,-.45)--(\x,-.55) node[below] {$\v$};}
\node[right] at (4.15,-.45) {$L$};
\end{tikzpicture}

\parbox{.94\linewidth}{\small\textbf{Figure 1.} Projections of the three convex hulls at $q_c$. Dots mark vertices. The horizontal coordinate is $\operatorname{arsinh} L$ to enlarge the gap near zero. Ticks give the original $L$ values. The plane $L=0$ separates bodies zero and one but crosses the third tetrahedron. Rotating the plane cycles the roles.}

\end{center}

\section{Filling three fixed convex regions}\label{fill}
We now need a solid body, positive density everywhere inside it and two adjustable parameters. It is important to keep the boundary still while the concentrations move.

\paragraph{Rounding each tetrahedron.}
In body zero the two pairs of points have different $x$ coordinates and nonparallel transverse directions, so they span a tetrahedron. At $q_*$ let $\lambda_j$ be its four affine barycentric coordinates. Define
\[
 F_0(x)=\sum_{j=1}^4 e^{-K\lambda_j(x)},\quad
 F_i(x)=F_0(R^{-i}x),\quad D_i=\{F_i<5\}.
\]
The Hessian of $F_0$ is a positive weighted sum of the squares of the differentials $\dd\lambda_j$, which span the dual space. The tetrahedron is inside $D_0$ since every summand is at most one on it. Conversely $F_0\le5$ implies $\lambda_j\ge-(\log 5)/K$ for every $j$. As the coordinates sum to one this confines the sublevel sets to bounded enlargements shrinking to the tetrahedron. Fix $K$ large enough that the first two closed bodies retain the margins $L<-1/20$ and $L>1/20$, with cyclic analogues. The level 5 is regular by strict convexity and the presence of smaller values. From the interior minimum the boundary radius $r_*(\omega)$ is smooth in the direction $\omega$ because the outward radial derivative there is positive. To map a unit ball smoothly onto the body, send radius $s$ to $s[b+\chi(s)(r_*(\omega)-b)]$ with $0<b<\min r_*$ and a smooth nondecreasing cutoff rising from zero near the centre to one near the boundary. The radial derivative is positive and the map is linear near the centre. The half-turn permutes the four summands.

\paragraph{From points to positive densities.}
Replace each mass by a nonnegative smooth radial bump of that mass, supported in a small ball about the moving point. Fix the radius small enough that these balls remain in a compact subset of their respective interiors for all $q$ near $q_*$. The potential of one bump outside its ball is the point potential by spherical averaging. Averaging again against a bump in another body leaves the pair potential energy exactly unchanged. This identity holds under small independent rigid motions of the groups. Its derivatives therefore give exactly the original forces and origin torques.

Let $b_i(x;q)$ denote the sum of the four bumps in body $i$. To fill the region between them put
\begin{equation}\label{density}
 \rho_i(x;q,\tau)=b_i(x;q)+\tau\,\psi(5-F_i(x)),\qquad
 \psi(s)=\begin{cases}e^{-1/s}&s>0,\\0&s\le0.\end{cases}
\end{equation}
This background is smooth and flat at the surface. The two Newtonian balance components of the filled bodies depend smoothly on $(q,\tau)$ because cross-body kernels have a fixed gap. At $\tau=0$ they are precisely~\eqref{force}. Lemma~\ref{root} and the implicit function theorem give a nearby root $q_\tau$ with invertible two-dimensional derivative for every sufficiently small positive $\tau$. Fix one such $\tau$ from now on. Each density is strictly positive in its open body.

\paragraph{Why there is no other plane that separates the system.}
Figure 1 tests one plane. To exclude \emph{every} possible partition, use the filled equilibrium at $q_\tau$. If opposite closed half-spaces contained two nonempty groups, their interiors would lie strictly on the respective sides. The total external force on one group would have a strictly signed normal component by positive density. All internal contributions cancel by antisymmetry of the force kernel. This contradicts balance. The conclusion is about the fixed regions alone and therefore persists when we change the fields inside them.

\section{A stress that stays small where matter fades}\label{operator}
\subsection{The equation for internal balance}
At this stage only the integrated Newtonian forces and torques vanish. To obtain a static spacetime we must enforce conservation at every point. In the fixed chart define the symmetric stress density
\[
 P^{ab}=V\sqrt{\det g}\, S^{ab},
\]
with both indices on $S$ raised by $g$. For the stationary tensor $T_{00}=V^2\rho$, $T_{0a}=0$, $T_{ab}=S_{ab}$, time conservation is automatic. Spatial conservation is $D_a(VS^{ab})=-\rho D^b V$, where $D$ is the spatial connection. Moving the volume factor inside the derivative gives
\begin{equation}\label{equil}
 \partial_a P^{ab}=-\Lx^b,\qquad
 \Lx^b=\Gamma^b_{ac}(g)P^{ac}
          +\sqrt{\det g}\,\rho\, g^{ba}\partial_a V .
\end{equation}
We will solve this equation separately on each body and extend its stress by zero. Summation over repeated spatial indices is understood.

The divergence of a symmetric compactly supported tensor pairs to zero with every Euclidean rigid field $\xi(x)=v+\om\times x$, because $\partial_a\xi_b$ is skew. Thus each load must have zero integral and zero origin torque. The next result supplies a converse with the estimate needed for the energy conditions. A uniform absolute bound on stress would give no information on its ratio to the density close to the surface.

\subsection{A localized inverse for divergence}
Fix one body $K_i$. Use the density $\rho_i$ of~\eqref{density}, denoted by $\rho$ in this section. Choose a smooth nonnegative bump $\zeta$ of integral one supported in a small ball deep inside the body, centred on its half-turn axis. With $\xi_1,\ldots,\xi_6$ a basis of rigid fields, subtract from a load $l$ the field $\zeta\sum c_j\xi_j$ so that the remainder $\Pi l$ pairs to zero with each $\xi_j$. The weighted Gram matrix $\int\zeta\,\xi_i\cdot\xi_j$ is positive definite for $\zeta$ positive on a ball. Hence this projection is bounded in each $C^k$ norm and in the relative norm
\[
 \|l\|_\rho=\sup_{D_i}|l|/\rho
\]
on loads vanishing outside $D_i$. The latter bound uses $\int\rho<\infty$ and a positive minimum of $\rho$ on the correction support. We choose the bump invariant under the stabilizing half-turn and transport it by $R$ to the other bodies.

\begin{lemma}\label{right}
There is a linear operator $\Op$ taking loads supported in $K_i$ to symmetric tensors supported in the same set, with $\Div\Op l=\Pi l$ in distributions. For integers $k\ge0$,
\[
 \|\Op l\|_{C^k}\le C_k\|l\|_{C^k},\qquad
 \|\Op l\|_\rho\le C\|l\|_\rho .
\]
The constants are uniform for the internal poses near $q_\tau$. The three operators can be taken equivariant under the six rotations.
\end{lemma}
\begin{proof}
The key is to integrate along segments from a fixed interior ball. Near the surface, a contributing segment must end where the density is even lower. Write $w=\Pi l$. We use an averaged Taylor formula, related to localized symmetric divergence constructions in~\cite{IO}. Let $v$ be a smooth test vector field and $E_{ij}=(\partial_i v_j+\partial_j v_i)/2$. Expand $v(y)$ about an interior point $a$ and put $d=y-a$. The constant and skew-linear terms disappear after pairing with $w(y)$ and integrating in $y$. The first-order term that remains is $w_k d_i E_{ik}(a)$. For the second-order integral remainder use
\[
 \partial_i\partial_j v_k=\partial_i E_{jk}+\partial_j E_{ik}-\partial_k E_{ij}.
\]
At $x=(1-s)a+sy$, the factor $1-s$ in Taylor's remainder turns each spatial derivative on the right into an $a$ derivative. Average in $a$ with weight $\zeta(a)$, and integrate these derivatives by parts. This produces
\begin{align*}
 \int w\cdot v
 &=\iint \zeta(a)w_k(y)d_i E_{ik}(a)\,\dd a\,\dd y\\
 &\quad+\int_0^1\iint w_k(y)\big[-\partial_{a_i} B_{ij}\,E_{jk}(x)
 -\partial_{a_j}B_{ij}\,E_{ik}(x)\\
 &\hspace{46mm}+\partial_{a_k}B_{ij}\,E_{ij}(x)\big]\,\dd a\,\dd y\,\dd s,
 \qquad B_{ij}=\zeta(a)d_i d_j .
\end{align*}
Define $\Op l$ as the negative symmetric coefficient of $E(x)$ after changing variables to $x$. Thus $\int(\Op l):E(v)=-\int w\cdot v$, giving the stated divergence. Only segments between $a$ and $y$ occur, so convexity gives the support assertion. The formula uses only Euclidean operations and the chosen bumps, giving equivariance.

Here is why changing variables loses no derivatives. In the first integral take $x=a$. For $s\le1/2$ change $a$ to $x$ at fixed $y$, and for $s\ge1/2$ change $y$ to $x$ at fixed $a$. The two inverse Jacobians are $(1-s)^{-3}$ and $s^{-3}$ respectively, both at most eight on their ranges. Each further derivative falls on a smooth coefficient or on $w$, with affine factors bounded by two. All integrations have bounded support. This proves the $C^k$ estimates, including for globally $C^k$ fields extended by zero.

For the relative estimate we need only compare $\rho(y)$ with $\rho(x)$. Pick $b<5$ such that all bumps, including their small allowed motions and the support of $\zeta$, lie in $\{F_i<b\}$. If $F_i(x)\le b$ the background gives a uniform lower bound there. Otherwise convexity gives $F_i(y)\ge F_i(x)>b$, since $F_i(a)<b$. Both densities then come entirely from the background and $\rho(y)\le\rho(x)$. Substituting $|w(y)|\le C\|l\|_\rho\rho(x)$ into the same two integrals proves the estimate. The first integral is confined to the interior bump. The argument also works for bounded measurable loads using essential suprema.
\end{proof}

\section{Solving the field equations}\label{branch}
We first solve conservation up to the six rigid modes on each body. The two adjustments of the mass distribution will cancel those residuals. Only then can we use the Bianchi identity to remove the gauge term in the field equations.
\subsection{First allow a net force and torque}
For a metric near flat space and a pose near $q_\tau$, solve on each body
\begin{equation}\label{fixed}
 P_i=-\Op_i\big(\Gamma(g):P_i+\rho_i\sqrt{\det g}\,\nabla_g V\big).
\end{equation}
The connection vanishes at flat space. Thus the part linear in $P_i$ has norm less than $1/2$ for sufficiently small metric perturbations, in $C^2$ when the metric is $C^3$ close and in the relative norm when it is $C^1$ close. Iteration from zero converges to the same field in both norms, since both control uniform size. It follows that
\begin{equation}\label{ratio}
 \|P_i\|_{\rho_i}\le C\|\dd V\|_\infty .
\end{equation}
The inverse in $C^2$ depends smoothly on the coefficients by the Neumann series. This solves the projected conservation equations. We still owe six moment conditions per body.

\paragraph{The reduced equations.}
In the fixed Cartesian spacetime chart put $H^\mu=\met^{\alpha\beta}\Gamma^\mu_{\alpha\beta}(\met)$ and lower its index using $\met$. We first solve
\begin{equation}\label{reduced}
 \Ric_{\mu\nu}(\met)-\nabla_{(\mu}H_{\nu)}
 =8\pi G\left(T_{\mu\nu}-\tfrac12\met_{\mu\nu}\tr_\met T\right).
\end{equation}
Parentheses denote symmetrization with factor $1/2$. In the coordinate expression for Ricci the mixed second derivatives cancel against the gauge term, leaving $-\tfrac12 g^{ab}\partial_a\partial_b\met_{\mu\nu}$ plus terms quadratic in first derivatives with smooth metric coefficients. Time reversal makes the $0i$ equations identities. We solve for the remaining seven components of $u=\met-\mink$. The matter on the right is determined by~\eqref{density} and~\eqref{fixed}, with $P=\sum_i P_i$.

\paragraph{A common neighbourhood of flat space.}
For clarity we give the functional estimates in a weighted Sobolev realization. Fix $p>3$ and $-1<\delta<-1/2$. Our $W^{k,p}_\delta$ norm sums the $L^p$ norms of
$\langle x\rangle^{j-\delta-3/p}\partial^j u$ for $0\le j\le k$, with $\langle x\rangle=(1+|x|^2)^{1/2}$. The Laplacian
\[
 \Delta:W^{4,p}_\delta\longrightarrow W^{2,p}_{\delta-2}
\]
is an isomorphism in this weight interval~\cite{Bartnik,ABS}. On dyadic annuli, rescaling to unit size gives the ordinary Sobolev embedding and product estimates with the indicated powers of radius. In particular $W^{4,p}_\delta$ controls three continuous derivatives with decay $O(\langle x\rangle^{\delta-j})$. Products of two first derivatives and products of $u$ with second derivatives lie in $W^{2,p}_{2\delta-2}\subset W^{2,p}_{\delta-2}$. The compactly supported $C^2$ matter terms lie in the target space as well.

Consequently the residual of~\eqref{reduced} is a smooth map between these spaces near $u=0$, with parameters $(G,q)$. At $G=0$ the flat metric solves it for every nearby pose and its linearization is seven copies of $-\Delta/2$. The implicit function theorem supplies a unique small branch $u(G,q)$ smooth in its parameters, with $u=O(G)$ in $W^{4,p}_\delta$. Uniqueness and the equivariant choices in Lemma~\ref{right} ensure the rotation symmetries of this branch. In particular~\eqref{ratio} is $O(G)$ uniformly in the allowed poses.

\subsection{Removing all eighteen residuals}
By~\eqref{fixed}, the remaining error in~\eqref{equil} on each body is exactly $(I-\Pi_i)\Lx_i$. It is zero if its six rigid moments vanish. By the symmetry argument of Section~\ref{seed}, it suffices to take the two integrals on body zero
\[
 B(G,q)=\left(\int\Lx_0\cdot e_x,\quad
                 \int\Lx_0\cdot(e_x\times x)\right).
\]
These vanish identically at $G=0$. The information we need is in their first derivative. Write $U=\partial_G V|_{G=0}$. The $00$ equation in~\eqref{reduced}, using $\partial_G\met_{00}|_0=-2U$ and $P_i(0)=0$, gives
\[
 \Delta U=4\pi\sum_i\rho_i,\qquad
 U(x)=-\int\frac{\sum_i\rho_i(y)}{|x-y|}\,\dd y .
\]
Since $\Gamma:P_i=O(G^2)$, the derivative of the load is $\rho_i\nabla U$. Its self-force cancels by exchanging $x,y$ and its self-torque cancels because the pair force is central. The singularity $|x-y|^{-2}$ is locally integrable. The two entries of $\partial_G B(0,q)$ are therefore the negatives of the filled Newtonian force and torque.

The quotient $B(G,q)/G$ extends smoothly by $\int_0^1\partial_G B(sG,q)\,\dd s$. At $(0,q_\tau)$ it vanishes and its derivative in $q$ is invertible by Section~\ref{fill}. A second application of the implicit function theorem chooses $q(G)$ with $q(0)=q_\tau$ and $B(G,q(G))=0$. It is the positions of the bumps inside the bodies that change. The boundaries do not move. Thus~\eqref{equil} holds everywhere and $\nabla^\mu T_{\mu\nu}=0$.

\subsection{Eliminating the gauge term}
Conservation now has a second use. Trace-reversing~\eqref{reduced}, taking the divergence and applying the contracted Bianchi identity gives
\[
 \nabla^\alpha\nabla_\alpha H_\nu+\Ric_{\nu\mu} H^\mu=0 .
\]
This is a spatial elliptic system because the fields are static. Here $H\in W^{3,p}_{\delta-1}$, in particular $H\in W^{2,p}_\delta$. On the latter space the operator differs from the componentwise Laplacian by terms with coefficients of sizes $O(u)$, $O(\partial u)$ and $O(\partial^2 u)+O(|\partial u|^2)$ multiplying two, one and zero derivatives. The same annular estimates bound the operator difference into $L^p_{\delta-2}$ by $C\|u\|_{W^{4,p}_\delta}$. The flat Laplacian is invertible also at this order. For small $G$ the kernel remains zero, so $H=0$. We have obtained the full Einstein equation.

\subsection{Smoothness without an infinite list of smallness conditions}
The estimate for $\Op$ in high derivative norms may grow with the order. We therefore explain why the fixed branch is smooth for a single interval of couplings. We already have a locally $C^{3,\alpha}$ metric for $\alpha<1-3/p$ and globally $C^2$ stresses $P_i$. To gain the next derivative we use translations of~\eqref{fixed}.

For loads supported in a slightly enlarged closed convex neighbourhood, the same integral formula works with the same interior bump. Its $C^0$ norm is bounded uniformly there. Conjugation by simultaneous translation of the input and output translates the bump and the six projection fields, as is seen by changing both $a$ and $y$ in the Taylor formula. The translated rigid fields span the same space. Hence the conjugated operator varies smoothly in operator norm on continuous fields supported in this enlarged set. It is the conjugated operator that has this property, even though translations themselves are not norm continuous on $C^0$. Indeed all parameter derivatives land on smooth compactly supported bump factors, polynomial coefficients or the finite Gram inverse, with the same bounded Jacobians. Small translated solutions have support there.

On this fixed $C^0$ space the inverse in~\eqref{fixed} exists uniformly for small translations by the original smallness of the connection, shrinking the coupling interval once if needed. If the metric is locally $C^{k+1,\alpha}$ with $0<\alpha<1$, its translated coefficients are $C^{k,\alpha}$ in the translation parameter in the uniform norm on that compact set. The same holds for the translated solution by inversion. Evaluation at a point gives $P_i\in C^{k,\alpha}$, including across the surface. Start with $k=2$ and $\alpha<1-3/p$. Schauder regularity in~\eqref{reduced} gives $u\in C^{k+2,\alpha}_{\rm loc}$, so induction proves smoothness. In particular the extended stress and density vanish to all orders at the boundary.

\section{The physical properties of the smooth family}\label{finish}
\subsection{Pointwise energy inequalities}
The metric is uniformly near flat space, so conversion from $P$ to the orthonormal stress costs a bounded factor. Equation~\eqref{ratio} yields $\max_j|p_j|\le CG\rho$ all the way up to the boundary from inside. For given $a>0$ fix, for example, $a'=\min(a/2,1/2)$ and take $CG<\min(a'/2,1/6)$. Then $\Theta\ge(1-3CG)\rho>0$. Positivity of the density in each $D_i$ and vanishing outside prove the claims about support. The positive gaps ensure there are exactly three connected components.

For two nonzero future causal vectors $(s,v),(t,w)$ in a static orthonormal frame, the contraction with $T$ is at least $(\rho-\max|p_j|)st>0$. For a timelike vector $(s,v)$ expressed in principal axes, trace reversal gives
\[
 (T-\tfrac12\met\tr_\met T)((s,v),(s,v))
 =\tfrac12\Theta(s^2-|v|^2)+\sum_j(\rho+p_j)v_j^2>0 .
\]
These are the strict dominant and strong conditions in the interiors. The bounds allow small tensions. Setting the stress identically to zero would remove the term that balances the local force in~\eqref{equil}.

\subsection{The end and its mass}
For a vacuum surface $\Sigma_i$ surrounding only $K_i$, the static Komar integral is
\[
 M_i=\frac1{4\pi G}\int_{\Sigma_i}\nu_g(V)\,\dd A_g
     =\int_{D_i} V\Theta\,\dd\vol_g>0 .
\]
This follows from~\eqref{lapse}, itself the $00$ component of the trace-reversed equation. Equivalently, take a compactly supported cutoff $\chi$ equal to one near $K_i$ and zero near the other two. The same mass is $-(4\pi G)^{-1}\int g(\nabla_g\chi,\nabla_g V)\,\dd\vol_g$. This form avoids making any choice of surface in a narrow gap. A large sphere gives the sum of the three masses.

We record the decay argument to justify both the flux at infinity and the uniformity in~\eqref{small}. The weighted estimates give $\partial^j u=O(G r^{\delta-j})$ through order three outside a fixed ball. In vacuum the reduced equations give
\[
 \Delta u=(\delta^{ab}-g^{ab})\partial_a\partial_b u+Q(\met,\partial\met),
 \qquad \Delta u=O(G^2 r^{2\delta-2}),
\]
where $Q$ is quadratic in first derivatives. The derivative of this source gains a power of $r^{-1}$. On compact sets its size is $O(G)$. Since $2\delta<-1$, the source is integrable. The decaying Newton potential of $\Delta u$ equals $u$ componentwise by harmonic uniqueness. Consequently
\begin{equation}\label{tail}
 u_{\mu\nu}=A_{\mu\nu}/r+O_2(G r^{2\delta}),\qquad
 A_{\mu\nu}=-(4\pi)^{-1}\int\Delta u_{\mu\nu}=O(G).
\end{equation}
Here $O_2$ means that each of the first two derivatives gains another power of $r^{-1}$. Indeed for $|y|<r/2$ the kernel difference from $1/r$ is bounded by $C|y|/r^2$. Its integral against the absolute source is $O(G r^{2\delta})$ since $2\delta>-2$. On the complementary region rescale $y$ by $r$, using local integrability at $y=x$ and the tail bound. Interior estimates for Poisson's equation on rescaled annuli give the first two derivative bounds for the remainder, using the source derivative bound. This proves~\eqref{small} outside the ball. On the remaining compact set it follows from the weighted norm estimate after decreasing $G_0$. There is just one end since the slice is $\R^3$ with a uniformly comparable metric.

For completeness, $H=0$ at leading order gives, for every Euclidean unit vector $n$,
\[
 \sum_j A_{ij} n_j=\tfrac12\left(-A_{00}+\sum_j A_{jj}\right)n_i .
\]
Hence $A_{ij}=A_{00}\delta_{ij}$. We have $V=1-A_{00}/(2r)+o_1(r^{-1})$. Its flux gives $A_{00}/(2G)$. Substitution of~\eqref{tail} into the ADM integral
\[
 \lim_{r\to\infty}\frac1{16\pi G}\int_{|x|=r}
 (\partial_jg_{ij}-\partial_i g_{jj})n_i\,\dd A_{\euc}
\]
gives the same number. This identifies both masses with $\sum_i M_i$.

\subsection{Geodesics and the meaning of strict convexity}
For small $G$ we have $\tfrac12\euc\le g\le\tfrac32\euc$ and $5/6\le V\le7/6$. Thus positive Euclidean separation yields a positive lower bound on physical length between different bodies. The slice is complete and minimizing segments exist by Hopf--Rinow. For endpoints in one body, comparison with the Euclidean chord puts every minimizing segment in a single fixed large ball. Indeed its Euclidean length is at most $\sqrt3$ times the chord length.

Recall $K_i=\{F_i\le5\}$. On this large ball the Euclidean Hessian of each $F_i$ has a positive lower bound. Since $g$ is $C^1$ close to flat, $\nabla_g^2 F_i=\partial^2 F_i-\Gamma(g)\partial F_i$ remains positive definite there. Along any affine minimizing segment with distinct endpoints the speed is positive and constant, hence $F_i$ has strictly positive second derivative. It is strictly below five at every intermediate point.

Along any affine spacetime geodesic $Z$ the quantities $E=V^2\dot t$ and $J=\met(\dot Z,\dot Z)$ are constant. The identity $g(\dot x,\dot x)=J+E^2/V^2$ bounds the coordinate velocities, so no finite affine interval can leave every compact subset of the position and velocity space. Smooth ODE continuation gives completeness for all causal types.

To see escape explicitly, choose a Euclidean unit vector $n$ pointing radially outwards at the initial point $x_0$ (any $n$ if $x_0=0$). Set $\dot x(0)=n$ and choose $\dot t(0)>0$ by the null equation. The constants above give a universal velocity bound and preserve future direction. By~\eqref{small} the spatial acceleration has size at most $C\eps/(1+|x|)^2$. As long as $n\cdot\dot x\ge1/2$, we have $|x(s)|\ge |x_0|+s/2$ for $s\ge0$. The total change in velocity on that interval is at most $2C\eps$. Taking this below $1/2$ closes the estimate by continuity. Thus one future null geodesic from each event reaches arbitrarily large radii. This finishes the proof of Theorem~\ref{main}.\hfill$\square$

\section{A density jump invisible from the exterior}\label{hard}
The smooth solution has an extremely dilute outer layer. Can we keep its entire vacuum field and give the density a strictly positive inner trace instead? The lapse equation suggests changing a second normal derivative while preserving the metric and its first derivatives at the surface. The important point is to avoid a comparable change in stress there.

\begin{proposition}\label{comp}
For a fixed sufficiently small positive coupling in Theorem~\ref{main}, there are piecewise smooth static companions with the same exterior, arbitrarily close in global $C^1$ in both metric and inverse. They are $C^{1,1}$ across the interfaces. On the closed bodies, using inner traces, the energy and stress inequalities persist, with positive boundary density and zero boundary stress. The Einstein equation holds almost everywhere without a surface layer and the stress-energy tensor is conserved in distributions. The masses, completeness and strict spatial convexity persist.
\end{proposition}
\begin{proof}
Write $\Phi=\log V$, $h=V^2g$. For any smooth static fields define the matter by the Einstein tensor. Then
\begin{align}
 8\pi G S&=\Ein(h)-2\,\dd \Phi\otimes\dd \Phi+|\dd \Phi|_h^2 h,\label{conf}\\
 4\pi G\Theta&=e^{2\Phi}\Delta_h \Phi .\notag
\end{align}
Here $\Ein(h)$ is the three-dimensional Einstein tensor. To check the cancellation, the spatial block of the four-dimensional Einstein tensor is $\Ein(g)-V^{-1}(\nabla_g^2 V-g\Delta_g V)$. For $g=e^{-2\Phi}h$ the two terms both contain $\nabla_h^2 \Phi-h\Delta_h \Phi$, which cancels, leaving~\eqref{conf}. The second identity follows from~\eqref{lapse}. Only the active density sees the second derivative of $\Phi$ when $h$ is held fixed.

Put $d_i=5-F_i$, $d_+=\max(d,0)$ and
\[
 w=\sigma\sum_i(d_i)_+^2,\qquad \Phi_\sigma=\Phi+w,\qquad
 V_\sigma=e^w V,\quad g_\sigma=e^{-2w}g ,
\]
where $\sigma>0$ is an amplitude. Then $V_\sigma^2g_\sigma=h$. The perturbation and its first derivatives vanish at every surface. Its $C^1$ size is $O(\sigma)$, and it has bounded one-sided second derivatives. In an inner collar, write $d=d_i$. There
\[
 \Delta_h w=2\sigma(|\dd d|_h^2+d\,\Delta_h d),\qquad
 \Theta_\sigma=e^{2w}\Theta+\frac{e^{2(\Phi+w)}}{4\pi G}\Delta_h w .
\]
The parenthesis is bounded below by a positive constant on a sufficiently narrow collar because $d$ is a defining function. The stress changes only through first derivatives in~\eqref{conf}. Thus, in the new metric,
\[
 \Theta_\sigma\ge e^{2w}\Theta+c_0\sigma/G,\qquad
 \|S_\sigma\|_{g_\sigma,\mathrm{op}}\le e^{2w}\|S\|_{g,\mathrm{op}}+C\sigma d/G .
\]
The same estimate for the trace error has a factor three. Consequently $\rho_\sigma\ge e^{2w}\rho+c_0\sigma/(2G)$ after narrowing the collar. Choose it so that $3Cd\le c_0/2$ and $Cd<a'c_0/2$. This gives the required relative stress bound even in the limit from the inside. At $d=0$ the stress is zero and the density trace is positive. On the remaining compact interiors the original strict inequalities have a positive margin, so sufficiently small $\sigma$ works simultaneously. These choices may depend on the fixed solution and the stress tolerance.

The continuous first derivatives imply that weak second derivatives are the bounded piecewise derivatives without interface measures. Thus $T_\sigma=\Ein(\met_\sigma)/(8\pi G)$ holds almost everywhere with no singular matter. To check conservation, integrate the classical divergence against a compactly supported test vector on each side. The interface terms are contractions with the normal covector. It is spatial, and every component of the inner stress-energy trace except the time-time entry vanishes. The exterior trace is zero. Thus the boundary terms vanish for arbitrary spacetime tests. Equivalently,
\[
 \int T_\sigma{}^\mu{}_\nu\,\nabla^{(\sigma)}_\mu X^\nu\,\dd\vol_{\met_\sigma}=0 .
\]
Here the volume denotes the positive Lorentzian volume density. On each compact set the pairing is continuous on $C^1$ tests. Smooth approximation thus permits $X^\nu=\psi^\nu/\sqrt{|\det\met_\sigma|}$ for a smooth compactly supported coordinate test density $\psi$. This yields the coordinate formulation used in the formal proof.

The exterior fluxes are unchanged. To see that shortest paths still exist, minimize spatial energy on $[0,1]$ with fixed endpoints. Uniform metric comparison bounds a minimizing sequence in $H^1$. A subsequence converges weakly there and uniformly, so lower semicontinuity gives a minimizer. The weak Euler--Lagrange equation makes its momentum absolutely continuous. Its velocity is then continuous and the geodesic equation gives a $C^2$ curve of constant speed. Reparametrization shows that it minimizes length. The earlier speed and Hessian arguments apply, since they use only first derivatives and the metric bounds. Locally Lipschitz Christoffel symbols give uniqueness and continuation.
\end{proof}

\section{Removing symmetry in the Newtonian derivative}\label{n3}
The construction of Theorem~\ref{main} needed only two balance equations. It leaves a natural question. Could the Newtonian root be degenerate in directions hidden by symmetry? We return to the \emph{original four points per body}, before adding the background in~\eqref{density}.

Fix body zero. Each of bodies one and two now has an independent translation and three rotation angles. Use the chart
$x\mapsto u+R_z(\omega_z)R_y(\omega_y)R_x(\omega_x)x$
about the same origin. Denote these twelve parameters by $z$. For each starting pose $q$ in the square $\B$, let $W_q(z)$ collect first the force and origin torque on body one, then those on body two, using only interactions with other bodies. The total force and total origin torque vanish identically by pairwise cancellation of central forces. The omitted six components on body zero are therefore determined by the other twelve.

\begin{theorem}\label{relative}
For every $q\in\B$, $D_zW_q(0)$ is bijective. At the unique symmetric root $q_*$ all eighteen components vanish, in particular $W_{q_*}(0)=0$. For any smooth one-parameter perturbation $H(s,z)$ near $(0,0)$ with $H(0,z)=W_{q_*}(z)$ near zero, there is a unique local smooth solution branch $z(s)$ through zero.
\end{theorem}
\begin{proof}
For a point in a moving body the infinitesimal variation is $\dot x=u+\omega\times x$ and for body zero it vanishes. Put $d=y-x$, $b=d\cdot d$, and $F=m_xm_y d/b^{3/2}$. The two derivatives added to the appropriate rows are
\[
 \dot F=\frac{m_xm_y}{b^{3/2}}\left(\dot d-\frac{3d(d\cdot\dot d)}b\right),
 \qquad
 \dot M=\dot x\times F+x\times\dot F .
\]
In particular the torque arm moves. Sum over the four points of the receiving body and the eight external points, once for each coordinate variation. The pairwise distance bound makes this a smooth map near $z=0$.

Let $J(q)=D_z W_q(0)$. To avoid testing a small floating-point determinant we exhibit a fixed rational matrix $Y_{12}$ such that
\begin{equation}\label{row}
 \sup_{q\in\B}\|I-Y_{12}J(q)\|_\infty<1673/10^6 .
\end{equation}
For clarity, the following is also a short recipe for checking the certificate. Take the 144 integer entries $N_{ij}$ of \prooflink{YnumI} in \prooflink{GR110N3IntData.lean}, so $Y_{12}=10^{-7}N$. They were chosen by inverting an interval midpoint matrix at $q_c$ and rounding. Only the following residual check is needed to justify the choice.

Use the dyadic rules of Lemma~\ref{root} in the derivative formulas, conservatively adding one unit even at an exact upper square root, to enclose each $J_{kj}$ in $[l_{kj},h_{kj}]/D$, $D=2^{140}$. With $P=10^7 D$, the lower endpoint numerator for the residual entry $(i,j)$ is
\[
 P\,\delta_{ij}-\sum_k\max(N_{ik}l_{kj},N_{ik}h_{kj}).
\]
Use the minimum instead for the upper endpoint. For each row sum the larger absolute numerator in each column, divide by $P$ and round upwards in units of $10^{-9}$. The ceilings, indexed by the output coordinates after applying the preconditioner, are
\[
\begin{array}{c|rrrrrr}
 \text{body}&u_x&u_y&u_z&\omega_x&\omega_y&\omega_z\\\hline
 1&1367419&1672784&1336157&195680&363667&281140\\
 2&1367419&1672784&1336157&195680&363667&281140
\end{array}
\]
The companion supplies the row computation and its kernel checks. In particular $1672784<1673000$, proving~\eqref{row}. A vector in the kernel of $J$ would have norm at most $0.001673$ times itself. Injectivity in equal finite dimensions gives bijectivity. The balance at $q_*$ follows from Lemma~\ref{root} and the rotations. Applying the implicit function theorem to $H$ proves the last assertion.
\end{proof}

The box in~\eqref{row} varies the two base parameters. The twelve derivatives are evaluated at zero relative displacement at each such base. Only $q_*$ is asserted to be balanced there. The local continuation concerns Newtonian forces and torques. The relativistic existence proof uses the two symmetric adjustments and makes no assertion of a general nonsymmetric Einstein branch.

\section{Interpretation and verification}
For two positive Newtonian bodies a separating plane settles the force question. For three it is essential to ask which bodies lie entirely on each side. Here the same strict convexity that gives a plane for every pair also lets us confine the stress to each body by integrating along internal segments. The third body makes force cancellation possible, and the density estimate lets that cancellation persist in a smooth weak gravitational field. No material crosses the gaps. The small stress ratios describe a family of equilibria, leaving the choice and dynamical stability of a specific constitutive law open.

\paragraph{Formal companion.}
The entry point for Theorem~\ref{main} is
\begin{center}\prooflink{GR110\_classical\_three\_body\_existence}.\end{center}
The strengthened statement in \prooflink{WPGR110WeakFinal.lean} includes the four-dimensional weak conservation law of Proposition~\ref{comp}. Theorem~\ref{relative} has a separate entry in \prooflink{GR110N3IntFinal.lean}. The offline guide displays the exact quantifiers, definitions, proof dependencies and build records. The written argument uses classical weighted Sobolev estimates. The Lean development builds its own weighted Hilbert spaces and estimates. There are also differences in presentation. For example, the formal statement identifies the balls by ambient homeomorphisms. Section~\ref{fill} gives a smooth identification by radial rescaling. The formal mass predicates use cutoffs. The surface interpretation follows by the divergence theorem.

\subsection*{Acknowledgment}
GPT-series agents assisted with the mathematical exploration, proof development, Lean formalization, and preparation of the manuscript.
The author is responsible for the mathematical statements and the accompanying proof materials released with this work.

\begingroup\small\raggedright
\endgroup
\end{document}